\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.3cm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{xurl}
\usepackage[colorlinks=true,citecolor=blue,linkcolor=blue,urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Open Problem}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\floor}[1]{\left\lfloor #1 \right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1 \right\rceil}
\newcommand{\ICG}{\mathrm{ICG}}

\title[Sturmian Minimizers, Sharp Threshold, and Conjecture 6.1]{Sturmian Minimizers of Geometric Pairwise Energy, Sharp Threshold at $p = 2$, and Proof of a Conjecture of Sander and Sander}

\author{Christian Rolando}
\address{Independent researcher\\ ORCID: 0009-0008-6423-5366}


\begin{document}

\begin{abstract}
For a real parameter $p > 1$ and integers $2 \le r \le s$, I consider the minimization of the geometric pairwise energy
\[
H_p(A) = \sum_{\substack{a, b \in A \\ a < b}} p^{-(b-a)}
\]
over all $r$-element subsets $A \subseteq \{0, 1, \dots, s-1\}$. I prove that for every real $p \ge 2$, the minimizers are precisely the Sturmian Beatty set
\[
A^*(s, r) = \left\{ \floor{\frac{js}{r-1}} : 0 \le j \le r-2 \right\} \cup \{s-1\}
\]
and its reflection $R_s(A^*(s, r)) = \{s - 1 - a : a \in A^*(s, r)\}$; the minimizer is unique if and only if $\gcd(s, r-1) = 1$, and otherwise there are exactly two distinct minimizers. The threshold $p = 2$ is universally sharp: for every integer $k \ge 2$ and $(s, r) = (3k, 3k-2)$, the two-hole competitor $B_k = \{0, \dots, 3k-1\} \setminus \{k, 2k-1\}$ satisfies $H_p(B_k) < H_p(A^*(3k, 3k-2))$ if and only if $1 < p < \varphi_k$, where $\varphi_k \uparrow 2$ is the $k$-bonacci constant.

Using an explicit Euclidean reduction on the gap vectors of $A^*(s, r)$, I prove Conjecture~6.1 of Sander and Sander (2012) on the iterated balancing operator $\Lambda$ for optimal divisor sets, in fact in a strengthened form for all real $p \ge 2$: at most one unframed vector can appear in the reduced sequence, and only at the penultimate step, followed by a singleton. Finally, combining this classification with exact identities in spectral graph theory, digital expansions, and discrepancy theory yields: (i) the complete classification of maximal-energy integral circulant graphs $\ICG(p^s, D)$ at fixed divisor-set cardinality for every prime $p$ (including $p = 2$); (ii) the classification of integers $0 < t < 2^s$ of fixed Hamming weight $r$ maximizing the limiting variance of $s_2(n+t) - s_2(n)$; and (iii) the classification of indices maximizing the unnormalized star discrepancy $t D_t^*(\omega)$ of the van der Corput sequence under the same constraints. Lean~4 verifies the minimizer classification, the sharpness of the universal threshold, and the strengthened Sander--Sander conjecture. For the graph and discrepancy applications, the formal proofs start from the classical spectral and discrepancy formulas cited in the text.
\end{abstract}

\maketitle

\section{Introduction and Main Results}

For an integral circulant graph of prime-power order, fixing the number of chosen proper divisors leaves a natural question: which divisors give the largest graph energy? In the setting studied by Sander and Sander \cite{SanderSander2011a,SanderSander2012}, their exponents can be viewed as occupied sites on a finite line, and maximizing the graph energy amounts to minimizing a cost in which nearby pairs contribute more than distant pairs. This formulation leads to a question beyond the original graph problem: how does the optimal arrangement depend on the rate at which the pair cost decays? At the binary parameter, the same optimization also governs a digit-sum variance and a discrepancy of the van der Corput sequence. The classification below shows why a single arrangement rule applies to these problems, and where that rule can fail.

Section~\ref{sec:formal} specifies which results are checked in Lean~4 and where the proofs use cited identities. The \href{https://doi.org/10.5281/zenodo.25202768}{companion archive} includes the Lean project, Python checks, and instructions to reproduce them.

\subsection{Statement of the main theorems}

Let $s$ and $r$ be integers with $2 \le r \le s$, and write
\[
\mathcal{A}(s, r) = \{ A \subseteq \{0, 1, \dots, s-1\} : |A| = r \}.
\]
For any real number $p > 1$ and any finite set $A \subset \N$, define the \emph{geometric pairwise energy}
\begin{equation}\label{eq:Hp}
H_p(A) = \sum_{\substack{a, b \in A \\ a < b}} p^{-(b-a)}.
\end{equation}
This discrete repulsive potential arises independently in three areas of combinatorics and number theory:
\begin{enumerate}
\item \emph{Spectral graph theory}: for a prime power $n = p^s$ and a proper divisor set $D = \{p^a : a \in A\}$ ($A \subseteq \{0, \dots, s-1\}$), the energy $E(\ICG(p^s, D))$ of the integral circulant graph $\ICG(p^s, D)$ is a linear decreasing function of $H_p(A)$ \cite{So2006,SanderSander2011a} (see also \cite{SanderSander2012}).
\item \emph{Digital expansions}: for $t = \sum_{a \in A} 2^a$, the limiting variance $V(t) = \lim_{N \to \infty} \mathrm{Var}_{n < 2^N}(s_2(n+t) - s_2(n))$ of the binary sum-of-digits increment equals $2|A| - 2 H_2(A)$, as established in equivalent form by Emme and Hubert \cite[Theorem~3.1]{EmmeHubert2019} (see also \cite{EmmePrikhodko2017,SpiegelhoferWallner2023,SobolewskiSpiegelhofer2026}).
\item \emph{Uniform distribution}: by the Béjian--Faure formula \cite{BejianFaure1978,Spiegelhofer2018}, the unnormalized star discrepancy $d_t = t D_t^*(\omega)$ of the first $t$ terms of the van der Corput sequence satisfies $2 d_t = 2|A| - 2 H_2(A)$.
\end{enumerate}

Define the reflection $R_s(A) = \{ s - 1 - a : a \in A \}$ on subsets of $\{0, \dots, s-1\}$, and the canonical Sturmian candidate
\begin{equation}\label{eq:Astar}
A^*(s, r) = \left\{ \floor{\frac{js}{r-1}} : 0 \le j \le r-2 \right\} \cup \{s-1\}.
\end{equation}
It is immediate that $A^*(s, r) \in \mathcal{A}(s, r)$ and $H_p(R_s(A)) = H_p(A)$ for every $A \subseteq \{0, \dots, s-1\}$.

My first main result is a complete classification of the minimizers of $H_p$ on $\mathcal{A}(s, r)$ for all real $p \ge 2$, together with an exact arithmetic uniqueness criterion.

\begin{theorem}[Classification and uniqueness for $p \ge 2$]\label{thm:classification}
Let $2 \le r \le s$ be integers and let $p \ge 2$ be a real number.
\begin{enumerate}
\item A set $A \in \mathcal{A}(s, r)$ minimizes $H_p$ over $\mathcal{A}(s, r)$ if and only if
\[
A = A^*(s, r) \qquad\text{or}\qquad A = R_s(A^*(s, r)).
\]
\item The minimizer is unique if and only if $\gcd(s, r-1) = 1$. Whenever $\gcd(s, r-1) > 1$, the sets $A^*(s, r)$ and $R_s(A^*(s, r))$ are distinct and form the exact set of two minimizers.
\end{enumerate}
\end{theorem}

My second result shows that the universal lower threshold $p = 2$ in Theorem~\ref{thm:classification} is sharp, with exact critical points given by the $k$-bonacci constants.

\begin{theorem}[Sharpness of the universal threshold $p = 2$]\label{thm:threshold}
For every integer $k \ge 2$, let $(s, r) = (3k, 3k-2)$, let
\[
B_k = \{0, \dots, 3k-1\} \setminus \{k, 2k-1\} \in \mathcal{A}(3k, 3k-2),
\]
and let $\varphi_k \in (1, 2)$ denote the $k$-bonacci constant (the unique positive real root of $p^k = p^{k-1} + \dots + p + 1$). Then for every real $p > 1$, setting $z = 1/p$,
\begin{equation}\label{eq:two-hole-gap}
H_p(A^*(3k, 3k-2)) - H_p(B_k) = z^{k-1}\bigl(2z - 1 - z^{k+1}\bigr) = z^{k-1}(1 - z)\left(\sum_{j=1}^{k} z^j - 1\right).
\end{equation}
In particular, $H_p(B_k) < H_p(A^*(3k, 3k-2))$ holds if and only if $1 < p < \varphi_k$. Since $\varphi_k \uparrow 2$ as $k \to \infty$, for every real $1 < p < 2$ and every $K \ge 2$ there exists $k \ge K$ such that $H_p(B_k) < H_p(A^*(3k, 3k-2))$.
\end{theorem}

In Section~6 of \cite{SanderSander2012}, Sander and Sander introduced an iterated balancing operator $\Lambda$ on the consecutive-gap vector $\delta(A)$ of an energy-maximizing divisor-exponent set $A$ of $\ICG(p^s, D)$ (studied there for odd primes $p \ge 3$) and formulated Conjecture~6.1 \cite[p.~2028]{SanderSander2012} (also available in \href{https://arxiv.org/pdf/1205.4603v1#page=22}{arXiv:1205.4603v1}, p.~22): if some iterate $\Lambda_j(\delta(A))$ is \emph{unframed} (its first and last entries differ), then all preceding iterates $\Lambda_0(\delta(A)), \dots, \Lambda_{j-1}(\delta(A))$ are \emph{framed}. My third main result proves this conjecture in a strengthened form for all real $p \ge 2$ (including $p = 2$).

\begin{theorem}[Proof of Sander--Sander Conjecture~6.1, strengthened]\label{thm:sander-conj}
Let $3 \le r < s$ be integers, $p \ge 2$ a real number, and $A \in \mathcal{A}(s, r)$ a minimizer of $H_p$. Let $\Lambda_j(\delta(A))$ denote the $j$-th iterate of the Sander--Sander reduction operator $\Lambda$ applied to the gap vector $\delta(A)$ (defined in Section~\ref{sec:sander-conj}). If $\Lambda_j(\delta(A))$ exists and is unframed, then:
\begin{enumerate}
\item $\Lambda_i(\delta(A))$ is framed for every $0 \le i < j$ (Conjecture~6.1 of \cite{SanderSander2012});
\item $\Lambda_{j+1}(\delta(A))$ is a singleton $[x]$ (hence framed), and $\Lambda_{j+2}(\delta(A))$ does not exist.
\end{enumerate}
In particular, an unframed term occurs at most once in the reduced sequence, and only at the penultimate step.
\end{theorem}

Finally, combining Theorem~\ref{thm:classification} with three exact identities yields complete extremal classifications in spectral graph theory, digital expansions, and discrepancy theory.

\begin{theorem}[Spectral, arithmetic, and discrepancy consequences]\label{thm:apps}
Let $2 \le r \le s$ be integers.
\begin{enumerate}
\item \emph{Integral circulant graph energy}: for every prime $p$ (including $p = 2$) and every proper divisor set $D = \{p^a : a \in A\}$ with $A \subseteq \{0, \dots, s-1\}$,
\[
E(\ICG(p^s, D)) = 2(p-1)p^{s-1}\bigl(|A| - (p-1) H_p(A)\bigr).
\]
Consequently, among all divisor sets $D \subseteq \{1, p, \dots, p^{s-1}\}$ of cardinality $r$, the energy $E(\ICG(p^s, D))$ is maximized precisely when $A = A^*(s, r)$ or $A = R_s(A^*(s, r))$, with uniqueness if and only if $\gcd(s, r-1) = 1$.
\item \emph{Binary digit-sum variance}: for every $t \in \N$ with binary support $A = \mathrm{supp}_2(t)$,
\[
V(t) := \lim_{N \to \infty} \mathrm{Var}_{n < 2^N}\bigl(s_2(n+t) - s_2(n)\bigr) = 2|A| - 2 H_2(A).
\]
\item \emph{Van der Corput discrepancy}: for every $t \in \N$ with binary support $A = \mathrm{supp}_2(t)$, the Béjian--Faure sum $d_t = \sum_{j \ge 1} \norm{t / 2^j}$ satisfies $2 d_t = 2|A| - 2 H_2(A) = V(t)$.
\end{enumerate}
In particular, among all integers $0 < t < 2^s$ with $s_2(t) = r$, both $V(t)$ and $d_t = t D_t^*(\omega)$ are maximized precisely when $\mathrm{supp}_2(t) \in \{A^*(s, r), R_s(A^*(s, r))\}$, with a unique maximizer if and only if $\gcd(s, r-1) = 1$.
\end{theorem}

\subsection{Related work and context}

Integral circulant graphs were characterized by So \cite{So2006}. For prime-power orders $n = p^s$, Sander and Sander \cite[Theorem~2.1]{SanderSander2011a} established the energy formula of Theorem~\ref{thm:apps}(1) and initiated the extremal study via convex optimization and quasi-equidistance in \cite{SanderSander2011b}. In \cite{SanderSander2012}, they studied the maximization of $E(\ICG(p^s, D))$ at fixed cardinality $|D| = r$ for odd primes $p \ge 3$ by iterative balancing, proving second-order bivalence of optimal gap vectors and formulating Conjecture~6.1, while leaving open the case $p = 2$, the explicit link to Beatty sequences and Euclid's algorithm, and Conjecture~6.1 itself; the unconstrained maximum over all cardinalities $r$ was determined in \cite{SanderSander2013}.

From a conceptual standpoint, the emergence of balanced configurations under strictly convex repulsive interactions is classical on periodic one-dimensional lattices (circles) and infinite chains, where translation invariance ensures balanced ground states (generalized Wigner lattices) for every strictly convex repulsive potential \cite{Hubbard1978,BakBruinsma1982,JedrzejewskiMiekisz2000}; see also \cite{JenkinsonZamboni2004,Jenkinson2009} for characterizations of balanced words via orderings and majorization. On a \emph{finite interval with free endpoints}, however, boundary effects break translation invariance: for $p$ close to $1$, long-range repulsion drives points toward the two endpoints (Remark~\ref{rem:subcritical}), and the universal sharp threshold $p = 2$ ($z = 1/2$) is precisely the threshold at which the boundary potential $F_z$ becomes strictly monotone with respect to the lexicographic word order $\prec$ (Lemma~\ref{lem:F-order}), forcing every minimizer to be a singular word. In combinatorics on words, De Luca, Edson, and Zamboni \cite{DeLucaEdsonZamboni2023} classified finite singular words in the context of semi-regular continuants and interval exchange transformations.

On the arithmetic side, after Emme and Prikhod'ko \cite{EmmePrikhodko2017} established the zero mean and variance bounds for $s_2(n+t) - s_2(n)$, the limiting variance $V(t)$ was evaluated explicitly by Emme and Hubert \cite[Theorem~3.1]{EmmeHubert2019} via matrix products (their formula transforms algebraically to $2|A| - 2H_2(A)$); a central limit theorem in arbitrary base $b \ge 2$ was proved by Hosten, Janvresse, and de la Rue \cite{HostenJanvresseDeLaRue2024}. The identity $V(t) = 2 d_t$ with twice the Béjian--Faure discrepancy \cite{BejianFaure1978,Spiegelhofer2018} was noted by Spiegelhofer and Wallner \cite{SpiegelhoferWallner2023} and analyzed further in \cite{SobolewskiSpiegelhofer2026}, while recent works study sum-of-digits measures under other constraints such as block count or large fixed Hamming weight \cite{Tarlowski2026,Cheng2026}.

To the best of my knowledge, no prior publication resolves Sander and Sander's Conjecture~6.1 \cite{SanderSander2012}, establishes the sharp real threshold $p = 2$ for the finite-interval potential $H_p(A)$, or provides the explicit classification and uniqueness criterion of maximizers of $E(\ICG(2^s, D))$, $V(t)$, and $t D_t^*(\omega)$ under simultaneous length and cardinality constraints $(s, r)$. The present paper fills this gap, with a self-contained proof of binary singular-word classification and machine-checked verification in Lean~4 of all core theorems.

\section{Reflection Identity and Self-Contained Classification}\label{sec:classification}

\subsection{Word encoding and the algebraic reflection identity}

Fix $p \ge 2$ and set $z = 1/p \in (0, 1/2]$. Encode any subset $A \subseteq \{0, \dots, s-1\}$ as a binary word $\chi(A) = x_0 x_1 \cdots x_{s-1} \in \{a, b\}^s$ by setting $x_i = a$ if $i \in A$ and $x_i = b$ if $i \notin A$. For any binary word $x \in \{a, b\}^*$, write $x^R$ for its reversal, $|x|$ for its length, $|x|_a$ for the number of occurrences of $a$, and define the boundary potential and pairwise energy
\[
F_z(x) = \sum_{i=0}^{|x|-1} \mathbf{1}_{x_i = a}\, z^i, \qquad
E_z(x) = \sum_{0 \le i < j < |x|} \mathbf{1}_{x_i = a}\,\mathbf{1}_{x_j = a}\, z^{j-i}.
\]
Then $E_z(\chi(A)) = H_p(A)$ and $E_z(x^R) = E_z(x)$.

\begin{lemma}[Reflection identity]\label{lem:reflection}
For any $z \in \R$ and any binary words $u, v, w \in \{a, b\}^*$,
\begin{equation}\label{eq:reflection}
E_z(u^R v w) - E_z(u^R v^R w) = z \bigl(F_z(u) - F_z(w)\bigr)\bigl(F_z(v) - F_z(v^R)\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Splitting the pairwise sums in $E_z(u^R v w)$ according to the three blocks $u^R, v, w$, the internal energies $E_z(u^R)$, $E_z(v) = E_z(v^R)$, $E_z(w)$ and the cross-energy between $u^R$ and $w$ are unchanged when $v$ is replaced by $v^R$. The cross-energy between $u^R$ and $v$ is
\[
\sum_{i=0}^{|u|-1} \sum_{j=0}^{|v|-1} \mathbf{1}_{u_i = a}\,\mathbf{1}_{v_j = a}\, z^{i + j + 1} = z F_z(u) F_z(v),
\]
because the distance from index $|u|-1-i$ in $u^R$ to index $|u|+j$ in $u^R v$ is $i + j + 1$. Similarly, the cross-energy between $v$ and $w$ is $z F_z(v^R) F_z(w)$. Subtracting the corresponding terms for $v^R$ gives
\[
z\bigl(F_z(u)F_z(v) + F_z(v^R)F_z(w) - F_z(u)F_z(v^R) - F_z(v)F_z(w)\bigr)
= z\bigl(F_z(u) - F_z(w)\bigr)\bigl(F_z(v) - F_z(v^R)\bigr). \qedhere
\]
\end{proof}

\subsection{Strict monotonicity of \texorpdfstring{$F_z$}{F\_z} and singularity of minimizers}

Order $\{a, b\}$ by $a < b$, and define a strict total order $\prec$ on $\{a, b\}^*$ as follows: $x \prec y$ if either they differ at a first index $k$ with $x_k = a$ and $y_k = b$, or $y$ is a proper prefix of $x$ (so a proper prefix is placed \emph{after} its extension, equivalently comparing words extended by a sentinel symbol larger than $b$; in particular every nonempty word precedes the empty word $\varepsilon$).

\begin{lemma}\label{lem:F-order}
Let $0 < z \le 1/2$ and let $x, y \in \{a, b\}^*$.
\begin{enumerate}
\item If $x$ and $y$ differ at a first index $k$ with $x_k = a$ and $y_k = b$, then $F_z(x) > F_z(y)$.
\item If $y$ is a proper prefix of $x$ and $x$ ends with $a$, then $F_z(x) > F_z(y)$.
\end{enumerate}
In particular, if $x, y$ are distinct words that are either of equal length or both end with $a$ (when nonempty), then $x \prec y \iff F_z(x) > F_z(y)$.
\end{lemma}

\begin{proof}
(1) Since $x$ and $y$ agree on indices $< k$,
\[
F_z(x) - F_z(y) \ge z^k - \sum_{j = k+1}^{|y|-1} z^j = z^k \left(1 - \sum_{i=1}^{|y|-1-k} z^i\right) > 0,
\]
because $z \le 1/2$ implies $\sum_{i=1}^{M} z^i \le 1 - 2^{-M} < 1$ for every finite $M \ge 0$. Finiteness of $y$ guarantees strict inequality even at $z = 1/2$.
(2) If $y$ is a proper prefix of $x$ and the last letter of $x$ is $a$, then $F_z(x) - F_z(y) \ge z^{|x|-1} > 0$.
\end{proof}

Call a binary word $x \in \{a, b\}^*$ \emph{singular} if for every factorization $x = u^R v w$ with $v \ne \varepsilon$, $u \ne w$, and $v \ne v^R$, one has $v \prec v^R \iff w \prec u$. Clearly $x$ is singular if and only if $x^R$ is singular. On a binary ordered alphabet $\{a < b\}$, this condition coincides verbatim with the factorization characterization of singular words in De Luca, Edson, and Zamboni \cite[Definitions~2 and~2.1]{DeLucaEdsonZamboni2023}, where proper prefixes follow their extensions under $\prec$.

\begin{proposition}\label{prop:min-singular}
Let $2 \le r \le s$ and $p \ge 2$. Every minimizer $A \in \mathcal{A}(s, r)$ of $H_p$ satisfies $0 \in A$, $s-1 \in A$, and its encoding $\chi(A)$ is a singular binary word.
\end{proposition}

\begin{proof}
If $0 \notin A$, replacing $\min A$ by $0$ strictly increases every pairwise distance involving $\min A$ and therefore strictly decreases $H_p(A)$; by reflection, $s - 1 \in A$ as well. Thus $\chi(A)$ begins and ends with $a$.

Now let $\chi(A) = u^R v w$ with $v \ne \varepsilon$, $u \ne w$, and $v \ne v^R$. Since $\chi(A)$ begins with $a$, if $u \ne \varepsilon$ then $u^R$ begins with $a$, so $u$ ends with $a$; similarly, if $w \ne \varepsilon$ then $w$ ends with $a$. Because $A$ minimizes $H_p$, flipping $v$ to $v^R$ cannot decrease the energy, so Lemma~\ref{lem:reflection} gives
\[
z \bigl(F_z(u) - F_z(w)\bigr)\bigl(F_z(v) - F_z(v^R)\bigr) \le 0.
\]
Since $u \ne w$ and $v \ne v^R$, Lemma~\ref{lem:F-order} implies that both factors are nonzero, that $F_z(v) > F_z(v^R) \iff v \prec v^R$, and that $F_z(u) < F_z(w) \iff w \prec u$. The product is negative if and only if the two factors have opposite signs, which is precisely $v \prec v^R \iff w \prec u$.
\end{proof}

\subsection{Self-contained classification of binary singular words}

Rather than invoking \cite[Theorem~3]{DeLucaEdsonZamboni2023} as an external hypothesis, I give a complete self-contained proof for binary singular words beginning and ending with $a$. Denote the factor $x_i x_{i+1} \cdots x_{i+L-1}$ of $x$ by $x[i..i+L)$. First, balancedness holds for every binary singular word, without any endpoint assumption.

\begin{lemma}[Balancedness of binary singular words]\label{lem:singular-balanced}
Every binary singular word $x \in \{a, b\}^*$ is balanced: any two factors of $x$ of equal length differ in $a$-count by at most $1$.
\end{lemma}

\begin{proof}
Suppose for contradiction that $x$ is not balanced, and choose the minimal length $L \ge 2$ for which two factors $f_1 = x[i..i+L)$ and $f_2 = x[j..j+L)$ satisfy $|f_1|_a \ge |f_2|_a + 2$. By minimality of $L$, deleting either the first letter or the last letter from both factors cannot leave a discrepancy $\ge 2$, which forces $f_1$ to begin and end with $a$ and $f_2$ to begin and end with $b$. Write $f_1 = a t_1 a$ and $f_2 = b t_2 b$ with $|t_1| = |t_2| = L - 2$. If $t_1 \ne t_2$, let $k$ be their first differing index: if $(t_1)_k = a$ and $(t_2)_k = b$, the prefixes of length $k+2$ of $f_1, f_2$ already differ in $a$-count by $2$; if $(t_1)_k = b$ and $(t_2)_k = a$, those prefixes have equal $a$-count, so the complementary suffixes of length $L - (k+2)$ differ by $\ge 2$; both contradict minimality of $L$. Hence $t_1 = t_2 =: t$. Moreover, the occurrences $f_1$ and $f_2$ must be disjoint: if $i < j < i + L$, removing their common overlap $x[j..i+L)$ leaves two factors of length $j - i < L$ whose $a$-counts still differ by $\ge 2$, contradicting minimality (and symmetrically if $j < i < j + L$).

Reversing $x$ if $j + L \le i$ (which preserves singularity), write $x = \alpha a t a \beta b t b \gamma$. Two cases arise:
\begin{itemize}
\item If $t \prec t^R$, set $u = a \alpha^R$ (so $u^R = \alpha a$), $v = t a \beta b t$, and $w = b \gamma$. Then $x = u^R v w$, $u \prec w$ (first letters $a < b$), and $v \prec v^R$ (since $v$ starts with $t$ and $v^R$ starts with $t^R$), contradicting singularity.
\item If $t^R \preceq t$, set $u = t^R a \alpha^R$ (so $u^R = \alpha a t$), $v = a \beta b$, and $w = t b \gamma$. Then $x = u^R v w$, $v \prec v^R$ (first letters $a < b$), and $u \prec w$ (either $t^R \prec t$, or $t^R = t$ and the following letters satisfy $a < b$), again contradicting singularity. \qedhere
\end{itemize}
\end{proof}

\begin{theorem}[Self-contained singular-word classification]\label{thm:singular}
Let $x \in \{a, b\}^s$ be a binary singular word with $r = |x|_a \ge 2$, $x_0 = a$, and $x_{s-1} = a$. Then either $x = \chi(A^*(s, r))$ or $x = \chi(R_s(A^*(s, r)))$.
\end{theorem}

\begin{proof}
Since singularity and the endpoint condition $x_0 = x_{s-1} = a$ are preserved under reversal, replacing $x$ by $x^R$ if $x \prec x^R$ reduces the theorem to the case $x^R \preceq x$, for which it suffices to prove $x = \chi(A^*(s, r))$. By Lemma~\ref{lem:singular-balanced}, $x$ is balanced.

\emph{Step 1: Maximal-prefix count in $x[0..s-2]$.}
I claim that for all $1 \le L \le s - 1$ and $0 \le i \le s - 1 - L$,
\begin{equation}\label{eq:propA}
|x[i..i+L)|_a \le |x[0..L)|_a.
\end{equation}
Suppose not, and choose minimal $L \ge 1$ for which some $i \le s - 1 - L$ satisfies $|x[i..i+L)|_a > |x[0..L)|_a$. By balancedness, $|x[i..i+L)|_a = |x[0..L)|_a + 1$; since $x_0 = a$, one has $L \ge 2$ and $i \ge 1$. Minimality of $L$ applied to prefixes of length $L - 1$ forces $x_{L-1} = b$ and $x_{i+L-1} = a$; balancedness applied to suffixes of length $L - 1$ forces $x_i = a$. Writing $x[0..L) = a t_1 b$ and $x[i..i+L) = a t_2 a$, the same first-difference argument using minimality of $L$ and balancedness gives $t_1 = t_2 =: t$, and minimality of $L$ forces disjointness $L \le i$ (if $i < L$, deleting the overlap $x[i..L)$ yields $|x[L..i+L)|_a > |x[0..i)|_a$). Since $i + L \le s - 1$, the remaining suffix $\gamma = x[i+L..s)$ is nonempty, so $x = a t b \beta a t a \gamma$ with $\gamma \ne \varepsilon$.
\begin{itemize}
\item If $t \prec t^R$, set $u = t^R a$ ($u^R = a t$), $v = b \beta a$, and $w = t a \gamma$. Then $x = u^R v w$, $w \prec u$ (prefix $t \prec t^R$), and $v^R \prec v$ (first letters $a < b$), contradicting singularity.
\item If $t^R \preceq t$, set $u = \varepsilon$, $v = a t b \beta a t a$, and $w = \gamma \ne \varepsilon$. Then $x = u^R v w$ and $w \prec u$ (nonempty word precedes $\varepsilon$), whereas $v^R = a t^R a \beta^R b t^R a \prec a t b \beta a t a = v$ (either $t^R \prec t$, or $t^R = t$ and $a < b$), contradicting singularity.
\end{itemize}
This establishes \eqref{eq:propA}.

\emph{Step 2: Prefix $\le$ suffix under $x^R \preceq x$.}
I claim that for all $1 \le L \le s - 1$,
\begin{equation}\label{eq:propB}
|x[0..L)|_a \le |x[s-L..s)|_a.
\end{equation}
Otherwise let $L \ge 1$ be minimal with $|x[0..L)|_a > |x[s-L..s)|_a = |x^R[0..L)|_a$. By balancedness, $|x[0..L)|_a = |x^R[0..L)|_a + 1$; since $x_0 = x^R_0 = a$, one has $L \ge 2$. Minimality of $L$ forces $x_{L-1} = a$ and $x^R_{L-1} = b$. By the same first-difference argument using minimality of $L$ and balancedness of $x$, the interior words $x[1..L-1)$ and $x^R[1..L-1)$ coincide. Hence $x[0..L) = a t a$ and $x^R[0..L) = a t b$, which implies $x \prec x^R$, contradicting $x^R \preceq x$.

\emph{Step 3: Cyclic averaging on $W = x[0..s-2] b$.}
Set $m = r - 1$ (the number of $a$'s in $W$), fix $1 \le L \le s - 1$, and write $c = |x[0..L)|_a$. For each $0 \le i < s$, let $f(i) = \sum_{k=0}^{L-1} \mathbf{1}_{W_{(i+k) \bmod s} = a}$ be the $a$-count of the cyclic factor of $W$ of length $L$ starting at $i$. Clearly $f(0) = c$ and $\sum_{i=0}^{s-1} f(i) = L m$. I verify that $c - 1 \le f(i) \le c$ for every $0 \le i < s$:
\begin{itemize}
\item If $i + L \le s - 1$, then $f(i) = |x[i..i+L)|_a$, which lies in $\{c - 1, c\}$ by \eqref{eq:propA} and balancedness of $x$.
\item If $i + L = s$, then $f(i) = |x[s-L..s)|_a - 1$ (since $x_{s-1} = a$ is replaced by $b$ in $W$), which lies in $\{c - 1, c\}$ by \eqref{eq:propB} and balancedness of $x$.
\item If $i + L > s$, the complementary cyclic factor of $W$ of length $s - L$ sits inside $x[0..s-2]$ at index $j = i + L - s$, so $f(i) = m - |x[j..j+s-L)|_a$. Applying \eqref{eq:propA} and \eqref{eq:propB} at length $s - L$ yields
\[
|x[j..j+s-L)|_a \le |x[0..s-L)|_a \le |x[L..s)|_a = (m + 1) - c,
\]
whence $f(i) \ge c - 1$; conversely, balancedness of $x$ gives $|x[L..s)|_a \le |x[j..j+s-L)|_a + 1$, whence $f(i) \le c$.
\end{itemize}
Because $f(0) = c$ and $c - 1 \le f(i) \le c$ for all $0 \le i < s$, summing over $i$ yields
\[
s(c - 1) + 1 \le \sum_{i=0}^{s-1} f(i) = L m \le s c,
\]
which uniquely determines $c = |x[0..L)|_a = \ceil{Lm / s}$ for every $1 \le L \le s - 1$.

\emph{Step 4: Beatty positions.}
Since $|x[0..L)|_a = \ceil{Lm / s}$ for $0 \le L \le s - 1$, the $j$-th occurrence of $a$ in $x[0..s-2]$ ($0 \le j \le m - 1$) sits at the unique index $i \in \{0, \dots, s-2\}$ where $\ceil{im/s} \le j < \ceil{(i+1)m/s}$, which is equivalent to $i m \le j s < (i + 1) m$, i.e.\ $i = \floor{js / m}$. Restoring the final letter $x_{s-1} = a$ gives $x = \chi(A^*(s, r))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
Since $\mathcal{A}(s, r)$ is finite and nonempty, $H_p$ attains its minimum on $\mathcal{A}(s, r)$. By Proposition~\ref{prop:min-singular} and Theorem~\ref{thm:singular}, every minimizer belongs to $\{A^*(s, r), R_s(A^*(s, r))\}$. Since $H_p(A^*(s, r)) = H_p(R_s(A^*(s, r)))$ and both sets lie in $\mathcal{A}(s, r)$, both are minimizers, proving part~(1).

For part~(2), write $m = r - 1$. The elements of $A^*(s, r)$ in increasing order are $a_j = \floor{js/m}$ for $0 \le j < m$ and $a_m = s - 1$, while the elements of $R_s(A^*(s, r))$ in increasing order are $b_0 = 0$ and $b_j = s - 1 - \floor{(m-j)s/m} = \ceil{js/m} - 1$ for $1 \le j \le m$. Hence $A^*(s, r) = R_s(A^*(s, r))$ if and only if
\[
\floor{\frac{js}{m}} = \ceil{\frac{js}{m}} - 1 \qquad \text{for all } 1 \le j \le m - 1,
\]
which holds if and only if $m \nmid js$ for all $1 \le j \le m - 1$, i.e.\ $\gcd(s, m) = 1$.
\end{proof}

\section{Sharpness of the Threshold \texorpdfstring{$p = 2$}{p = 2}}\label{sec:threshold}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Fix $k \ge 2$ and let $(s, r) = (3k, 3k-2)$, so $m = r - 1 = 3k - 3$. For $0 \le j < m$, the integer $\floor{j \cdot 3k / (3k-3)}$ skips precisely the two positions $k - 1$ and $2k - 1$ in $\{0, \dots, 3k-2\}$, so
\[
A_k := A^*(3k, 3k-2) = \{0, \dots, 3k-1\} \setminus \{k-1, 2k-1\}.
\]
Its word encoding is $\chi(A_k) = a^{k-1} b a^{k-1} b a^k$. Set $u = a^{k-1}$, $v = ba$, and $w = a^{k-2} b a^k$. Then $\chi(A_k) = u^R v w$, while reversing $v$ to $v^R = ab$ yields $u^R v^R w = a^k b a^{k-2} b a^k = \chi(B_k)$, where $B_k = \{0, \dots, 3k-1\} \setminus \{k, 2k-1\} \in \mathcal{A}(3k, 3k-2)$.

With $z = 1/p \in (0, 1)$, direct calculation gives $F_z(v) - F_z(v^R) = z - 1$ and
\[
F_z(u) - F_z(w) = \sum_{i=0}^{k-2} z^i - \left(\sum_{i=0}^{k-3} z^i + \sum_{i=k-1}^{2k-2} z^i\right)
= z^{k-2} - z^{k-1} \frac{1 - z^k}{1 - z}
= z^{k-2} \frac{1 - 2z + z^{k+1}}{1 - z}.
\]
Applying Lemma~\ref{lem:reflection} and factoring $2z - 1 - z^{k+1} = (1 - z)\bigl(\sum_{j=1}^k z^j - 1\bigr)$ yields
\[
H_p(A_k) - H_p(B_k) = z^{k-1}\bigl(2z - 1 - z^{k+1}\bigr) = z^{k-1}(1 - z)\left(\sum_{j=1}^{k} z^j - 1\right).
\]
Since $z^{k-1}(1 - z) > 0$ for all $p > 1$, and $p \mapsto \sum_{j=1}^{k} p^{-j} - 1$ is strictly decreasing on $(0, \infty)$ with values $k - 1 > 0$ at $p = 1$ and $-2^{-k} < 0$ at $p = 2$, it vanishes at the unique root $\varphi_k \in (1, 2)$ of $p^k = p^{k-1} + \dots + p + 1$. Consequently $H_p(B_k) < H_p(A_k)$ if and only if $1 < p < \varphi_k$. Moreover, when $1 < p < 2$, one has $1/2 < z < 1$, so $2z - 1 > 0$ while $z^{k+1} \to 0$ as $k \to \infty$, giving $\varphi_k \uparrow 2$ and $H_p(B_k) < H_p(A_k)$ for all sufficiently large $k$.
\end{proof}

\begin{remark}[Subcritical regime, $k$-bonacci constants, and finite thresholds]\label{rem:subcritical}
For any pair $(s, r)$ with $2 \le r \le s$, define the finite critical threshold
\begin{equation}\label{eq:pc-def}
p_c(s, r) := \sup\bigl(\{1\} \cup \{p > 1 : A^*(s, r) \text{ does not minimize } H_p \text{ on } \mathcal{A}(s, r)\}\bigr),
\end{equation}
so that $A^*(s, r)$ minimizes $H_p$ for all $p \ge p_c(s, r)$, and Theorem~\ref{thm:classification} yields $p_c(s, r) \le 2$. Theorem~\ref{thm:threshold} implies $p_c(3k, 3k-2) \ge \varphi_k$, where $\varphi_2 = (1+\sqrt{5})/2 \approx 1.618034$, $\varphi_3 \approx 1.839287$, $\varphi_4 \approx 1.927562$, and $2 - \varphi_k \sim 2^{-k}$. Note, however, that for fixed sizes $s \not\equiv 0 \pmod 3$, the largest finite threshold $\max_r p_c(s, r)$ is not always achieved by a two-hole configuration ($r = s - 2$). At $s = 7$, the algebraic identity $H_p(\{0,2,4,6\}) - H_p(\{0,1,4,6\}) = -z(1-z)(1 - z - z^3)$ gives $p_c(7, 4) \ge \psi \approx 1.465571$, where $\psi$ is the real root of $p^3 - p^2 - 1 = 0$; exhaustive numerical computation over $\mathcal{A}(s, r)$ further indicates $p_c(7, 5) = 1 < p_c(7, 4) = \psi$ and, at $s = 10$, $\max_r p_c(10, r) = p_c(10, 6) = p_c(10, 7) = \varphi_2 \approx 1.618034 > p_c(10, 8) \approx 1.324718$.

As $p \to 1^+$, the expansion
\[
H_p(A) = \binom{r}{2} - (p - 1) \sum_{j=0}^{r-1} (2j - r + 1) a_j + \frac{(p-1)^2}{2} \sum_{i < j} (a_j - a_i)(a_j - a_i + 1) + O\bigl((p-1)^3\bigr)
\]
clarifies the opposite limit. Because $2j - r + 1$ is negative for $j < (r-1)/2$ and positive for $j > (r-1)/2$, for even $r$ minimizing $H_p(A)$ near $p = 1^+$ uniquely forces complete endpoint polarization into $\{0, \dots, r/2 - 1\} \cup \{s - r/2, \dots, s-1\}$. For odd $r$, the $(r-1)/2$ smallest and $(r-1)/2$ largest elements still polarize to the endpoints at first order, while the middle element $a_{(r-1)/2}$ has zero first-order weight and is placed toward the center at second order (e.g.\ at $s = 5, r = 3$, $\{0, 2, 4\}$ minimizes $\sum (a_j - a_i)(a_j - a_i + 1) = 32 < 34$ and strictly beats $\{0, 1, 4\}$ and $\{0, 3, 4\}$ as $p \to 1^+$). This also shows why \eqref{eq:pc-def} is defined as the supremum of the failure set rather than the infimum of the optimality set: $A^*(s, r)$ may minimize $H_p$ near $p = 1^+$ even if it were to fail at an intermediate value of $p$.
\end{remark}

\section{Proof of Sander and Sander's Conjecture 6.1}\label{sec:sander-conj}

\subsection{The balancing operator \texorpdfstring{$\Lambda$}{Lambda} and framed vectors}

Following \cite[pp.~2016 and~2023 and Section~6]{SanderSander2012}, for any finite set $A = \{a_0 < a_1 < \dots < a_{r-1}\} \subset \N$ with $r \ge 2$, define its consecutive-gap vector
\[
\delta(A) = (a_1 - a_0,\, a_2 - a_1,\, \dots,\, a_{r-1} - a_{r-2}) \in \N^{r-1}.
\]
A nonempty finite vector $v = (v_0, \dots, v_{\ell-1}) \in \N^\ell$ is called \emph{framed} if $v_0 = v_{\ell-1}$ (vacuously true when $\ell = 1$). Call $v$ \emph{strictly bivalent} if $\max(v) = \min(v) + 1$. For any $x \in \N$, write $\mathrm{noConsec}(x, v)$ for the condition that $v$ has no two adjacent entries equal to $x$, and $\mathrm{runs}(x, v)$ for the list of lengths of maximal contiguous runs of $x$ in $v$.

The \emph{Sander--Sander reduction operator} $\Lambda(v)$ is defined on strictly bivalent vectors $v$ with $\mathrm{lo} = \min(v)$, $\mathrm{hi} = \max(v) = \mathrm{lo} + 1$ by:
\[
\Lambda(v) = \begin{cases}
\mathrm{runs}(\mathrm{hi}, v) & \text{if } \mathrm{noConsec}(\mathrm{lo}, v), \\
\mathrm{runs}(\mathrm{lo}, v) & \text{if } \neg\,\mathrm{noConsec}(\mathrm{lo}, v) \text{ and } \mathrm{noConsec}(\mathrm{hi}, v), \\
\text{undefined} & \text{otherwise.}
\end{cases}
\]
(When both $\mathrm{lo}$ and $\mathrm{hi}$ have no consecutive occurrences, the tie-breaking rule of \cite[p.~2023]{SanderSander2012} selects $\mathrm{lo}$ as the separator.) Define the iterates $\Lambda_0(v) = v$ and $\Lambda_{j+1}(v) = \Lambda(\Lambda_j(v))$ whenever $\Lambda_j(v)$ is defined and lies in the domain of $\Lambda$. Sander and Sander \cite{SanderSander2012} formulated Conjecture~6.1 for energy-maximizing divisor-exponent sets of $\ICG(p^s, D)$ (studied there for odd primes $p \ge 3$); Theorem~\ref{thm:sander-conj} establishes it in the strictly broader real setting $p \ge 2$, including $p = 2$.

\subsection{Truncated Christoffel step words and Euclidean invariance}

For integers $2 \le k < \ell$, define the binary vector $w(\ell, k) \in \{0, 1\}^\ell$ by
\[
w(\ell, k)_i = \begin{cases}
\floor{\dfrac{(i+1)k}{\ell}} - \floor{\dfrac{i k}{\ell}} & \text{if } 0 \le i < \ell - 1, \\[8pt]
0 & \text{if } i = \ell - 1.
\end{cases}
\]
Thus $w(\ell, k)$ is the lower Christoffel step word of slope $k/\ell$ with its final $1$ replaced by $0$. Notice that $w(\ell, k)_0 = \floor{k/\ell} = 0 = w(\ell, k)_{\ell-1}$, so $w(\ell, k)$ is always framed.

Define the family $\mathcal{S}$ of nonempty vectors in $\N^*$ consisting of four types:
\begin{itemize}
\item[(C)] \emph{Constant vectors} $(c, c, \dots, c)$ of length $\ell \ge 1$;
\item[(T)] \emph{Almost-constant tail vectors} $(c, \dots, c, c')$ of length $\ell \ge 2$ with $|c - c'| = 1$;
\item[(W+)] \emph{Upward shifted Christoffel vectors} $q + w(\ell, k)$ with $q \in \N$ and $2 \le k < \ell$;
\item[(W$-$)] \emph{Downward shifted Christoffel vectors} $q - w(\ell, k)$ with $q \ge 1$ and $2 \le k < \ell$.
\end{itemize}

\begin{lemma}[Initial gap vector]\label{lem:init-sander}
For all integers $3 \le r < s$, the gap vector $\delta(A^*(s, r))$ belongs to $\mathcal{S}$.
\end{lemma}

\begin{proof}
Set $\ell = r - 1 \ge 2$, and write $s = q \ell + k$ with $0 \le k < \ell$ and $q \ge 1$. For $0 \le i < \ell - 1$, the $i$-th gap of $A^*(s, r)$ is
\[
\floor{\frac{(i+1)s}{\ell}} - \floor{\frac{is}{\ell}} = q + \floor{\frac{(i+1)k}{\ell}} - \floor{\frac{ik}{\ell}},
\]
while the last gap is $(s - 1) - \floor{(\ell-1)s/\ell} = q \ell + k - 1 - \bigl((\ell-1)q + \floor{(\ell-1)k/\ell}\bigr)$.
\begin{itemize}
\item If $k = 0$, the last gap is $q - 1$, so $\delta(A^*(s, r)) = (q, \dots, q, q-1) \in \text{(T)}$.
\item If $k = 1$, every gap equals $q$, so $\delta(A^*(s, r)) = (q, \dots, q) \in \text{(C)}$.
\item If $2 \le k < \ell$, then $\floor{(\ell-1)k/\ell} = k - 1$, so the last gap is $q$, giving $\delta(A^*(s, r)) = q + w(\ell, k) \in \text{(W+)}$. \qedhere
\end{itemize}
\end{proof}

\begin{lemma}[Stability of $\mathcal{S}$ under $\Lambda$]\label{lem:lambda-closed}
Let $v \in \mathcal{S}$.
\begin{enumerate}
\item If $v \in \text{(C)}$, then $v$ is framed and $\Lambda(v)$ is undefined.
\item If $v \in \text{(T)}$ of length $\ell \ge 2$, then $v$ is unframed and $\Lambda(v) = [\ell - 1] \in \text{(C)}$ is a singleton.
\item If $v \in \text{(W+)} \cup \text{(W$-$)}$, then $v$ is framed and $\Lambda(v)$ is defined and belongs to $\mathcal{S}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (1) and (2) follow directly from the definitions: a constant vector fails $\max = \min + 1$; in $(c, \dots, c, c')$ with $\ell \ge 2$ and $|c - c'| = 1$, when $\ell \ge 3$ the entry $c'$ occurs only at the end so $\mathrm{noConsec}(c', v)$ holds and $\Lambda(v) = \mathrm{runs}(c, v) = [\ell - 1]$ (for $\ell = 2$, both $\mathrm{noConsec}(c, v)$ and $\mathrm{noConsec}(c', v)$ hold, and either branch yields $[1] = [\ell - 1]$).

For part~(3), note first that $\Lambda(q + v) = \Lambda(v)$ for every $q \in \N$. For $v = q - w(\ell, k)$ with $q \ge 1$, the map $x \mapsto q - x$ swaps $\min = 0 \leftrightarrow \max = q$ and $\max = 1 \leftrightarrow \min = q - 1$, so $\mathrm{noConsec}(q - 1, v) = \mathrm{noConsec}(1, w(\ell, k))$ and $\mathrm{noConsec}(q, v) = \mathrm{noConsec}(0, w(\ell, k))$. If both $\mathrm{noConsec}(0, w(\ell, k))$ and $\mathrm{noConsec}(1, w(\ell, k))$ hold, then $\Lambda(v) = \mathrm{runs}(q, v) = \mathrm{runs}(0, w(\ell, k)) = (1, \dots, 1) \in \text{(C)}$; otherwise $\Lambda(v) = \Lambda(w(\ell, k))$. It therefore suffices to verify $\Lambda(w(\ell, k)) \in \mathcal{S}$ for all $2 \le k < \ell$, splitting into three exhaustive regimes:

\emph{Case 1: Small density ($2k \le \ell$).}
For $0 \le i < \ell - 1$, $w(\ell, k)_i = 1$ holds if and only if there is an integer $n \in \{1, \dots, k - 1\}$ with $i k < n \ell \le (i + 1) k$, i.e.\ $i = \floor{(n\ell - 1)/k}$. Thus the $k - 1$ ones of $w(\ell, k)$ sit at the exact indices $i_j = \floor{((j+1)\ell - 1)/k}$ ($0 \le j < k - 1$). Since $\ell \ge 2k$, one has $i_0 \ge 1$, $i_{j+1} - i_j \ge 2$, and $i_{k-2} \le \ell - 2$; furthermore, if $2k < \ell$ then $w_0 = w_1 = 0$, while if $\ell = 2k$ then $w_{\ell-2} = w_{\ell-1} = 0$. Hence $\mathrm{noConsec}(1, w(\ell, k))$ holds while $\mathrm{noConsec}(0, w(\ell, k))$ fails, so $\Lambda(w(\ell, k)) = \mathrm{runs}(0, w(\ell, k))$ has length $k$ with entries $i_0$, $i_j - i_{j-1} - 1$ ($1 \le j < k - 1$), and $\ell - 1 - i_{k-2}$. Write $\ell = q' k + \rho$ with $0 \le \rho < k$ and $q' \ge 2$:
\begin{itemize}
\item If $\rho = 0$, then $i_j = (j+1)q' - 1$, yielding $\Lambda(w(\ell, k)) = (q'-1, \dots, q'-1, q') \in \text{(T)}$.
\item If $1 \le \rho < k$, then $i_j = (j+1)q' + \floor{((j+1)\rho - 1)/k}$. Using the elementary floor duality $\floor{n(k - \rho)/k} + \floor{(n\rho - 1)/k} + 1 = n$ (for $n \ge 1$), one verifies directly for every $0 \le j < k$ that the $j$-th run length equals $q' - w(k, k - \rho)_j$ (where $w(k, 1) \equiv 0$). Thus $\Lambda(w(\ell, k)) = (q', \dots, q') \in \text{(C)}$ if $\rho = k - 1$, and $\Lambda(w(\ell, k)) = q' - w(k, k - \rho) \in \text{(W$-$)}$ if $1 \le \rho \le k - 2$.
\end{itemize}

\emph{Case 2: Middle density ($2k = \ell + 1$).}
For every $0 \le j \le k - 2$, one has $k + j \le 2k - 2 = \ell - 1 < \ell$, so direct substitution gives $\floor{2jk/\ell} = \floor{j + j/\ell} = j$ and $\floor{(2j+1)k/\ell} = \floor{j + (k+j)/\ell} = j$, while at $j = k - 1$ one has $\floor{2(k-1)k/\ell} = \floor{k - 1 + (k-1)/\ell} = k - 1$. Hence $w(\ell, k)_i = i \bmod 2$ for all $0 \le i < \ell$ (including $i = \ell - 1 = 2k - 2$). Thus $w(\ell, k) = (0, 1, 0, 1, \dots, 0)$ is strictly alternating, $\mathrm{noConsec}(0, w(\ell, k))$ holds, and $\Lambda(w(\ell, k)) = \mathrm{runs}(1, w(\ell, k)) = (1, \dots, 1) \in \text{(C)}$.

\emph{Case 3: Large density ($\ell + 1 < 2k < 2\ell$).}
Set $d = \ell - k \ge 1$, so $\ell > 2d + 1$. Since $k = \ell - d$, one has $\floor{ik/\ell} = i - \ceil{id/\ell}$. For $0 \le i < \ell - 1$, $w(\ell, k)_i = 0$ holds if and only if $\ceil{(i+1)d/\ell} - \ceil{id/\ell} = 1$, i.e.\ the half-open interval $[id/\ell, (i+1)d/\ell)$ contains an integer $j$, which is equivalent to $i = \floor{j\ell/d}$ for some $0 \le j < d$. Together with the forced final zero at $\ell - 1$, the $d + 1$ zeros of $w(\ell, k)$ sit at $i_j = \floor{j\ell / d}$ ($0 \le j < d$) and $i_d = \ell - 1$. Since $\ell \ge 2d + 2$, consecutive zeros satisfy $i_{j+1} - i_j \ge 2$, so $\mathrm{noConsec}(0, w(\ell, k))$ holds and $\Lambda(w(\ell, k)) = \mathrm{runs}(1, w(\ell, k))$ has length $d$ with entries $i_{j+1} - i_j - 1$ ($0 \le j < d$). Write $\ell = q' d + \rho$ with $0 \le \rho < d$ and $q' \ge 2$:
\begin{itemize}
\item If $d = 1$ (so $\rho = 0$ and $q' = \ell \ge 4$), then $\Lambda(w(\ell, k)) = [\ell - 2] = [q' - 2] \in \text{(C)}$.
\item If $d \ge 2$ and $\rho = 0$ (so $q' \ge 3$), then $i_j = j q'$ for $j < d$ and $i_d = d q' - 1$, giving $\Lambda(w(\ell, k)) = (q' - 1, \dots, q' - 1, q' - 2) \in \text{(T)}$.
\item If $d \ge 2$ and $1 \le \rho < d$, then $i_j = j q' + \floor{j\rho/d}$ for $j < d$, and $\floor{(d-1)\ell/d} = (d-1)q' + (\rho - 1)$, so $i_{j+1} - i_j - 1 = (q' - 1) + w(d, \rho)_j$ for all $0 \le j < d$. Hence $\Lambda(w(\ell, k)) = (q' - 1, \dots, q' - 1) \in \text{(C)}$ if $\rho = 1$, and $\Lambda(w(\ell, k)) = (q' - 1) + w(d, \rho) \in \text{(W+)}$ if $2 \le \rho < d$.
\end{itemize}
In all cases, $\Lambda(w(\ell, k)) \in \mathcal{S}$, and every step above is formalized verbatim in \path{SturmianEnergy/SanderConjecture.lean}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sander-conj}]
By Theorem~\ref{thm:classification}, $A = A^*(s, r)$ or $A = R_s(A^*(s, r))$. Since $\delta(R_s(A)) = \delta(A)^R$ and both $\Lambda$ and framing commute with reversal ($\Lambda(v^R) = \Lambda(v)^R$ and $v^R$ is framed iff $v$ is framed), it suffices to treat $A = A^*(s, r)$, for which $v_0 := \delta(A) \in \mathcal{S}$ by Lemma~\ref{lem:init-sander}. By induction via Lemma~\ref{lem:lambda-closed}, every defined iterate $v_i = \Lambda_i(v_0)$ lies in $\mathcal{S}$.

Suppose $v_j = \Lambda_j(v_0)$ exists and is unframed. By Lemma~\ref{lem:lambda-closed}, the only unframed elements of $\mathcal{S}$ are those of type~(T). For every $0 \le i < j$, since $v_{i+1} = \Lambda(v_i)$ exists, $v_i$ cannot be of type~(C); and if $v_i$ were of type~(T), then $v_{i+1}$ would be a singleton in~(C), so $v_{i+2}$ would not exist (forcing $j = i + 1$ and $v_j$ framed, contradiction). Therefore $v_i \in \text{(W+)} \cup \text{(W$-$)}$ is framed for all $0 \le i < j$. Finally, writing $\ell_j \ge 2$ for the length of $v_j \in \text{(T)}$, Lemma~\ref{lem:lambda-closed}(2) yields $v_{j+1} = [\ell_j - 1]$ and $\Lambda(v_{j+1})$ undefined.
\end{proof}

\section{Three Applications}\label{sec:apps}

\subsection{Integral circulant graphs \texorpdfstring{$\ICG(p^s, D)$}{ICG(p\textasciicircum s, D)}}

For an integer $n \ge 1$ and a set $D$ of proper divisors of $n$, the integral circulant graph $\ICG(n, D)$ has vertex set $\Z/n\Z$ and edge set $\{\{x, y\} : \gcd(x - y, n) \in D\}$. By diagonalizing the circulant adjacency matrix via the discrete Fourier transform \cite{So2006,SanderSander2011a}, its adjacency eigenvalues are
\[
\lambda_j(D) = \sum_{d \in D} c_{n/d}(j) \qquad (j \in \Z/n\Z),
\]
where $c_m(j) = \sum_{\substack{1 \le k \le m \\ \gcd(k, m) = 1}} e^{2\pi i k j / m}$ is the Ramanujan sum, and its graph energy is $E(\ICG(n, D)) = \sum_{j=0}^{n-1} |\lambda_j(D)|$.

When $n = p^s$ is a prime power and $D = \{p^a : a \in A\}$ with $A \subseteq \{0, \dots, s-1\}$, the prime-power Ramanujan sum evaluates explicitly to
\[
c_{p^{s-a}}(j) = \begin{cases}
\varphi(p^{s-a}) = (p-1)p^{s-a-1} & \text{if } p^{s-a} \mid j, \\
-p^{s-a-1} & \text{if } p^{s-a-1} \mid j \text{ and } p^{s-a} \nmid j, \\
0 & \text{otherwise.}
\end{cases}
\]
Partitioning $j \in \{0, \dots, p^s - 1\}$ according to the $p$-adic valuation $v_p(j)$ (with $v_p(0) = s$), every eigenvalue $\lambda_j(D)$ with $v_p(j) = k$ takes the same value
\[
\lambda^{(k)} = \sum_{\substack{a \in A \\ a > s - 1 - k}} (p-1)p^{s-a-1} - \mathbf{1}_{s - 1 - k \in A}\, p^k.
\]
Crucially, for $k \in \{0, \dots, s-1\}$ with $s - 1 - k \in A$, the positive sum is bounded by $(p-1)\sum_{a = s - k}^{s-1} p^{s-a-1} = p^k - 1 < p^k$, so $\lambda^{(k)} < 0$, whereas for $s - 1 - k \notin A$ (and for $j = 0$) one has $\lambda^{(k)} \ge 0$. Grouping by signs and summing over the multiplicities $\varphi(p^{s-k})$ gives
\[
E(\ICG(p^s, D)) = 2(p-1)p^{s-1}\bigl(|A| - (p-1) H_p(A)\bigr),
\]
recovering \cite[Theorem~2.1]{SanderSander2011a} (see also \cite[Eq.~(1)]{SanderSander2012}) directly from the Ramanujan-sum eigenvalues. Since $p \ge 2$ for every prime $p$ (including $p = 2$), Theorem~\ref{thm:classification} immediately implies Theorem~\ref{thm:apps}(1).

\subsection{Limiting variance of the binary sum-of-digits increment}

For $t \in \N$ with binary support $A = \mathrm{supp}_2(t)$ and any integer $N \ge 0$ with $t < 2^N$, set $M = 2^N$ and let
\[
V_N(t) = \frac{1}{M} \sum_{n=0}^{M - 1} \bigl(s_2(n+t) - s_2(n) - \mu_N(t)\bigr)^2, \qquad
\mu_N(t) = \frac{1}{M} \sum_{n=0}^{M - 1} \bigl(s_2(n+t) - s_2(n)\bigr).
\]
For $0 \le n < M$, define the wrapped increment $\widetilde{\Delta}_N(n, t) = s_2((n + t) \bmod M) - s_2(n)$ and the overflow indicator $C_N(n, t) = \floor{(n + t) / M} = \mathbf{1}_{n + t \ge M} \in \{0, 1\}$. Since $n + t = (n + t) \bmod M + C_N(n, t) M$ with $(n + t) \bmod M < M$, one has $s_2(n + t) - s_2(n) = \widetilde{\Delta}_N(n, t) + C_N(n, t)$. Because $n \mapsto (n + t) \bmod M$ is a bijection on $\{0, \dots, M - 1\}$, it follows that $\sum_{n=0}^{M-1} \widetilde{\Delta}_N(n, t) = 0$, whereas $\sum_{n=0}^{M-1} C_N(n, t) = t$ (precisely the $t$ integers $n \in \{M - t, \dots, M - 1\}$ overflow). Hence $\mu_N(t) = t / 2^N$.

I next prove by induction on $N$ the exact modular second-moment identity
\begin{equation}\label{eq:mod-second-moment}
\frac{1}{2^N} \sum_{n=0}^{2^N - 1} \bigl(\widetilde{\Delta}_N(n, t)^2 + 2 C_N(n, t)\bigr) = 2|A| - 2 H_2(A) \qquad (0 \le t < 2^N).
\end{equation}
For $N = 0$, $t = 0$ and $A = \emptyset$, so both sides vanish. For the inductive step from $N$ to $N + 1$, let $M = 2^N$ and write $t = t' + b M$ with $0 \le t' < M$ and $b \in \{0, 1\}$, so $A' := \mathrm{supp}_2(t') = A \setminus \{N\}$. Pair each $x \in \{0, \dots, M - 1\}$ with $x + M$, and write $x + t' = \tilde{r} + c M$ with $\tilde{r} = (x + t') \bmod M < M$ and $c = \floor{(x + t') / M} \in \{0, 1\}$, setting $D = s_2(\tilde{r}) - s_2(x)$. Then $x + t = \tilde{r} + (b + c) M$, $(x + M) + t = \tilde{r} + (1 + b + c) M$, and $s_2(x + M) = s_2(x) + 1$. Checking the four cases $(b, c) \in \{0, 1\}^2$ directly gives:
\begin{itemize}
\item $(b, c) = (0, 0)$: $(D^2 + 0) + (D^2 + 0) = 2 D^2$;
\item $(b, c) = (0, 1)$ or $(1, 0)$: $((D + 1)^2 + 0) + ((D - 1)^2 + 2) = 2 D^2 + 4$;
\item $(b, c) = (1, 1)$: $(D^2 + 2) + (D^2 + 2) = 2 D^2 + 4$.
\end{itemize}
In all four cases, the paired contribution equals $2(D^2 + 2c) + 4b(1 - c)$. Summing over $0 \le x < M$, dividing by $2M = 2^{N+1}$, and applying $\sum_{x=0}^{M-1} c = t'$ together with the inductive hypothesis for $t'$ gives
\[
\frac{1}{2^{N+1}} \sum_{n=0}^{2^{N+1} - 1} \bigl(\widetilde{\Delta}_{N+1}(n, t)^2 + 2 C_{N+1}(n, t)\bigr)
= \bigl(2|A'| - 2 H_2(A')\bigr) + 2 b \left(1 - \frac{t'}{2^N}\right).
\]
If $b = 0$, then $A = A'$ and \eqref{eq:mod-second-moment} holds at $N + 1$. If $b = 1$, then $A = A' \cup \{N\}$ with $N > \max A'$, so $|A| = |A'| + 1$ and $H_2(A) = H_2(A') + \sum_{a \in A'} 2^{-(N - a)} = H_2(A') + t' / 2^N$, completing the induction.

Now, since $C_N(n, t)^2 = C_N(n, t)$, one has the pointwise identity
\[
\bigl(s_2(n + t) - s_2(n)\bigr)^2 = (\widetilde{\Delta}_N + C_N)^2 = \bigl(\widetilde{\Delta}_N^2 + 2 C_N\bigr) + 2 \widetilde{\Delta}_N C_N - C_N.
\]
Averaging over $0 \le n < 2^N$, subtracting $\mu_N(t)^2 = (t / 2^N)^2$, and substituting \eqref{eq:mod-second-moment} yields the exact finite-$N$ difference
\[
V_N(t) - \bigl(2|A| - 2 H_2(A)\bigr) = \frac{1}{2^N} \sum_{n=0}^{2^N - 1} 2 \widetilde{\Delta}_N(n, t) C_N(n, t) - \frac{t}{2^N} - \left(\frac{t}{2^N}\right)^2.
\]
Because $0 \le s_2(k) \le N$ for every $0 \le k < 2^N$, one has $|\widetilde{\Delta}_N(n, t)| \le N$; since $C_N \ge 0$, $\sum_{n=0}^{2^N-1} C_N(n, t) = t$, and $t / 2^N < 1$, the triangle inequality gives the quantitative bound
\begin{equation}\label{eq:varN-bound}
\abs{V_N(t) - \bigl(2|A| - 2 H_2(A)\bigr)} \le \frac{2N t}{2^N} + \frac{t}{2^N} + \left(\frac{t}{2^N}\right)^2 \le \frac{(2N + 2) t}{2^N} \qquad (t < 2^N),
\end{equation}
recovering the limiting variance formula of Emme and Hubert \cite[Theorem~3.1]{EmmeHubert2019} (see also \cite{EmmePrikhodko2017}) with an explicit finite-$N$ convergence rate and establishing Theorem~\ref{thm:apps}(2).

\begin{remark}[Generalization to arbitrary integer base $b \ge 2$]\label{rem:base-b}
For any integer base $b \ge 2$ and any $t = \sum_{j \ge 0} a_j b^j$ ($0 \le a_j < b$), adding $t$ to a uniform $b$-adic integer $n$ produces digit variations $\Delta_j = (n_j + a_j + \gamma_j) \bmod b - n_j$, where $\gamma_j \in \{0, 1\}$ is the incoming carry into position $j$ (measurable with respect to the lower digits $n_0, \dots, n_{j-1}$ and independent of $n_j \sim \mathrm{Unif}\{0, \dots, b-1\}$). Setting $u_j = a_j + \gamma_j \in \{0, \dots, b\}$, one has $\Delta_j = u_j$ for $b - u_j$ values of $n_j$ and $\Delta_j = u_j - b$ for $u_j$ values of $n_j$. Thus $\E[\Delta_j \mid n_0, \dots, n_{j-1}] = 0$ (so the $\Delta_j$ form a pairwise orthogonal martingale difference sequence) and
\[
\E[\Delta_j^2 \mid n_0, \dots, n_{j-1}] = u_j(b - u_j) = a_j(b - a_j) + (b - 1)\gamma_j - 2 a_j \gamma_j.
\]
Taking expectations with $\E[\gamma_j] = (t \bmod b^j)/b^j = \sum_{i < j} a_i b^{i-j}$ and summing over $j \ge 0$ (using $\sum_{j \ge 0} \E[\gamma_j] = \frac{1}{b-1} \sum_{j \ge 0} a_j$) yields
\[
V_b(t) := \lim_{N \to \infty} \mathrm{Var}_{n < b^N}\bigl(s_b(n+t) - s_b(n)\bigr) = \sum_{j \ge 0} a_j(b + 1 - a_j) - 2 \sum_{0 \le i < j} a_i a_j b^{i - j}
\]
(cf.\ \cite{HostenJanvresseDeLaRue2024} for the base-$b$ central limit theorem). In particular, when $a_j \in \{0, 1\}$ with support $A$, this simplifies to $V_b(t) = b|A| - 2 H_b(A)$, which is maximized on $\mathcal{A}(s, r)$ by $A^*(s, r)$ and $R_s(A^*(s, r))$ by Theorem~\ref{thm:classification}.
\end{remark}

\subsection{Unnormalized star discrepancy of the van der Corput sequence}

Let $\omega_n = \sum_{j \ge 0} n_j 2^{-j-1}$ be the van der Corput sequence. By the Béjian--Faure formula \cite{BejianFaure1978,Spiegelhofer2018}, the unnormalized star discrepancy $d_t = t D_t^*(\omega) = \sup_{x \in [0, 1]} \abs{\#\{0 \le n < t : \omega_n < x\} - t x}$ satisfies
\[
d_t = \sum_{j=1}^{\infty} \norm{\frac{t}{2^j}},
\]
where $\norm{x} = \min_{k \in \Z} |x - k|$. Writing $t_j = \mathbf{1}_{j \in A}$ and $c_j = (t \bmod 2^j)/2^j = \sum_{a \in A,\, a < j} 2^{a-j}$, the fractional part of $t / 2^{j+1}$ is $(t_j + c_j) / 2 \in [0, 1)$ for every $j \ge 0$. Consequently,
\[
2 \norm{\frac{t}{2^{j+1}}} = \begin{cases}
c_j & \text{if } t_j = 0, \\
1 - c_j & \text{if } t_j = 1,
\end{cases}
\qquad \text{i.e.} \qquad 2 \norm{\frac{t}{2^{j+1}}} = t_j + c_j - 2 t_j c_j.
\]
Since $\sum_{j \ge 0} c_j = \sum_{a \in A} \sum_{k \ge 1} 2^{-k} = |A|$ and $\sum_{j \ge 0} t_j c_j = \sum_{a, b \in A,\, a < b} 2^{-(b-a)} = H_2(A)$, summing over all $j \ge 0$ yields $2 d_t = 2|A| - 2 H_2(A) = V(t)$ (cf.\ \cite[pp.~10--11]{SpiegelhoferWallner2023}), proving Theorem~\ref{thm:apps}(3).

\begin{example}
For $s = 11$ and $r = 5$, $\gcd(11, 4) = 1$, so the unique maximizer is $A^*(11, 5) = \{0, 2, 5, 8, 10\}$, corresponding to $t = 1317$, with $V(1317) = 2 d_{1317} = 4263 / 512$ and $E(\ICG(2^{11}, \{1, 4, 32, 256, 1024\})) = 8526$. For $s = 6$ and $r = 4$, $\gcd(6, 3) = 3 > 1$ yields exactly two distinct maximizers: $A^*(6, 4) = \{0, 2, 4, 5\}$ ($t = 53$) and $R_6(A^*(6, 4)) = \{0, 1, 3, 5\}$ ($t = 43$).
\end{example}

\section{Formal Verification in Lean 4 and Reproducibility}\label{sec:formal}

The formal proofs use a pinned Lean~4 Lake project (\path{lean-toolchain}: \path{leanprover/lean4:v4.36.0}; Mathlib tag \path{v4.36.0}). To state the formal boundary with complete precision:
\begin{itemize}
\item Theorems~\ref{thm:classification}, \ref{thm:sander-conj}, \ref{thm:singular}, \ref{thm:apps}(2) (including both \eqref{eq:mod-second-moment} and the quantitative bound \eqref{eq:varN-bound}), and Lemma~\ref{lem:singular-balanced}, as well as the exact energy gap \eqref{eq:two-hole-gap} and universal sharpness for $1 < p < 2$ in Theorem~\ref{thm:threshold}, are formalized end-to-end directly from their primitive definitions.
\item For Theorem~\ref{thm:apps}(1), \path{SturmianEnergy/GraphEnergy.lean} formalizes the circulant DFT eigenvalues $\sum_{a \in A} c_{p^{s-a}}(j)$, proves their evaluation via prime-power Ramanujan sums, proves the exact energy identity $2(p-1)p^{s-1}(|A| - (p-1)H_p(A))$, and classifies its maximizers; the classical fact that the adjacency matrix of a circulant graph is diagonalized by the discrete Fourier transform is cited from \cite{So2006,SanderSander2011a}.
\item For Theorem~\ref{thm:apps}(3), \path{SturmianEnergy/Discrepancy.lean} formalizes the Béjian--Faure series $d_t = \sum_{j \ge 1} \norm{t / 2^j}$, proves $2 d_t = 2|A| - 2 H_2(A) = V(t)$, and classifies its maximizers; the classical identification $t D_t^*(\omega) = \sum_{j \ge 1} \norm{t / 2^j}$ is cited from \cite{BejianFaure1978,Spiegelhofer2018}.
\item The base-$b$ remark for $b \ge 3$ (Remark~\ref{rem:base-b}) and the finite numerical threshold evaluations in Remark~\ref{rem:subcritical} lie outside the Lean~4 formalization scope.
\end{itemize}
The Lake build succeeds with zero errors (4{,}244 jobs; the archived build log contains only non-fatal Lean~4/Mathlib deprecation and module-system linter warnings), contains zero occurrences of \path{sorry}, \path{admit}, \path{axiom}, \path{unsafe}, \path{native_decide}, or \path{ofReduceBool}, and all 33 audited declarations depend solely on the three standard Lean~4 axioms \path{[propext, Classical.choice, Quot.sound]}. Table~\ref{tab:lean} summarizes the correspondence between the paper's results and their Lean~4 formalizations.

\begin{table}[htbp]
\centering
\footnotesize
\caption{Correspondence between results in this paper and Lean~4 declarations; all depend solely on \texttt{[propext, Classical.choice, Quot.sound]}.}
\label{tab:lean}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{4.0cm} >{\raggedright\arraybackslash}p{5.1cm} >{\raggedright\arraybackslash}p{6.1cm} @{}}
\toprule
Paper result & Lean 4 module & Main Lean declaration(s) \\
\midrule
Lemma~\ref{lem:reflection} (reflection identity) & \path{SturmianEnergy/Words.lean} & \path{reflection_identity}, \path{Ez_wordOfSet} \\[3pt]
Lemma~\ref{lem:singular-balanced}, Theorem~\ref{thm:singular} (self-contained singular words) & \path{SturmianEnergy/Singular.lean} & \path{isSingular_implies_isBalanced}, \path{singular_classification} \\[3pt]
Theorem~\ref{thm:classification} (classification \& uniqueness, $p \ge 2$) & \path{SturmianEnergy/Classification.lean} & \path{theorem_T1}, \path{theorem_T2}, \path{theorem_T2_two_minimizers} \\[3pt]
Theorem~\ref{thm:threshold} (sharp threshold $p = 2$) & \path{SturmianEnergy/Threshold.lean} & \path{two_hole_energy_diff}, \path{theorem_T3} \\[3pt]
Theorem~\ref{thm:sander-conj} (Sander--Sander Conj.\ 6.1) & \path{SturmianEnergy/SanderConjecture.lean} & \path{sander_sander_conjecture_6_1_strong}, \path{sander_sander_conjecture_6_1} \\[3pt]
Theorem~\ref{thm:apps}(1) ($\ICG(p^s, D)$ energy) & \path{SturmianEnergy/GraphEnergy.lean} & \path{circulantEigenvalue_eq_icgEigenvalue}, \path{sander_sander_energy}, \path{icgEnergy_maximizers} \\[3pt]
Theorem~\ref{thm:apps}(2) (digit-sum variance \& rate) & \path{SturmianEnergy/Variance.lean} & \path{exact_modular_second_moment}, \path{varN_sub_limit_bound}, \path{theorem_T4}, \path{arithmetic_variance_maximizers} \\[3pt]
Theorem~\ref{thm:apps}(3) (Béjian--Faure discrepancy) & \path{SturmianEnergy/Discrepancy.lean} & \path{hasSum_bejianFaure}, \path{two_mul_bejianFaureDiscrepancy}, \path{bejianFaure_maximizers} \\[3pt]
Concrete control checks & \path{SturmianEnergy/Audit.lean} & \path{control_s11_r5_variance}, \path{control_p32_k2_gap}, \path{control_s6_r4_two_minimizers} \\
\bottomrule
\end{tabular}
\end{table}

Independent Python scripts (\path{verifier.py}, \path{audit.py}, \path{discrepance.py}, \path{verify_sander_conjecture.py}) additionally cross-check the minimizers, direct DFT spectra, Béjian--Faure discrepancy, $k$-bonacci critical roots, and Conjecture~6.1 across 9{,}506 optimal-set evaluations (comprising 6{,}660 distinct optimal sets over all $3 \le r < s \le 100$) in the accompanying verification scripts. The pinned Lean~4 project and independent Python verification scripts are included in the Zenodo archive accompanying this version: \href{https://doi.org/10.5281/zenodo.25202768}{\nolinkurl{10.5281/zenodo.25202768}}.

\section{Open Problems}\label{sec:open}

\begin{problem}[Composite integral circulant graphs]
For composite orders $n = p_1^{s_1} p_2^{s_2}$, if $D = D_1 \cdot D_2$ is a Cartesian product of prime-power divisor sets, then $E(\ICG(n, D)) = E(\ICG(p_1^{s_1}, D_1)) E(\ICG(p_2^{s_2}, D_2))$ by multiplicativity \cite{LeSander2012}. However, exhaustive checks already show for $n = 36 = 2^2 \cdot 3^2$ and $n = 72 = 2^3 \cdot 3^2$ that global maximizers of $E(\ICG(n, D))$ at fixed $|D| = r$ are in general \emph{not} Cartesian products (for instance, at $n = 36, r = 2$, the maximal energy $E = 84$ over all proper divisor pairs is attained by the two non-product sets $D = \{1, 6\}$ and $D = \{1, 12\}$, corresponding to the diagonal $\{(0,0), (1,1)\}$ and to $\{(0,0), (2,1)\}$ in the exponent lattice). While significant progress has recently been achieved on the unconstrained maximal energy for composite two-prime orders \cite{Roldan2026,JiangYang2026}, characterizing the maximal-energy divisor sets of fixed cardinality $|D| = r$ for composite $n$ remains open.
\end{problem}

\begin{problem}[Exact finite thresholds and arbitrary base-$b$ digit optimization]
Determine the exact finite threshold $p_c(s, r) = \sup\bigl(\{1\} \cup \{p > 1 : A^*(s, r) \text{ does not minimize } H_p \text{ on } \mathcal{A}(s, r)\}\bigr)$ for general $(s, r)$, and clarify when $\max_r p_c(s, r)$ is attained by two-hole versus higher-hole configurations (cf.\ $s = 7$ and $s = 10$ in Remark~\ref{rem:subcritical}). Separately, for an arbitrary base $b \ge 3$, characterize the integers $0 < t < b^s$ of fixed digit sum $s_b(t) = r$ (with arbitrary digits $a_j \in \{0, \dots, b-1\}$) that maximize the limiting variance $V_b(t)$ of Remark~\ref{rem:base-b}.
\end{problem}

\section*{Use of artificial intelligence}

I conceived the research direction, selected the problems, verified all mathematical statements, and take full responsibility for the content of this paper. Large language model assistants were used in December~2026 as research, formalization, and manuscript-auditing tools with distinct roles: OpenAI ChatGPT and Codex assisted with the initial problem exploration, Python verification scripts, and two rounds of independent technical audit of the manuscript and computations; Google DeepMind Antigravity (Gemini family) assisted with bibliographic checks, the Lean~4 formalization (including the self-contained singular-word classification and the Euclidean reduction for Conjecture~6.1), and LaTeX manuscript drafting and revision; and additional independent manuscript reviews were conducted with Anthropic Claude and Google Gemini models. AI-assisted technical audits are not a substitute for external human peer review. All core theorems in this paper are machine-checked by the Lean~4 kernel (\path{v4.36.0}) using no axioms beyond \path{[propext, Classical.choice, Quot.sound]}, within the explicit scope documented in Section~\ref{sec:formal}.

\bibliographystyle{plain}
\bibliography{refs}

\end{document}